\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\m}{\mathfrak{m}}
\newcommand{\p}{\mathfrak{p}}
\newcommand{\n}{\mathfrak{n}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\rad}{rad}

\title[Hadamard difference sets with a cyclic odd part]{Hadamard difference sets in groups\\ with a cyclic odd quotient}
\author{David Niedbala Giraudin}
\address{ORCID: 0009-0009-1526-1178}
\date{November 2026}

\begin{document}
\begin{abstract}
Let $u>1$ be odd. We prove that the abelian group $C_2\times C_{2u^2}$ contains no
Hadamard difference set. Together with
the recently announced proof of the circulant Hadamard conjecture, this shows that
an abelian group of order $4u^2$ ($u>1$ odd) whose odd Sylow subgroups are all
cyclic never contains a Hadamard difference set, so Lander's conjecture holds for
Hadamard difference sets in these groups. More generally, let $G$ be a group of order $4u^2$ with a normal
subgroup $N$ such that $G/N\cong E\times C_{w^2}$, where $|E|=4$, $w>1$, $w\mid u$
and $\gcd(w,u/w)=1$. If every prime divisor of $u/w$ is self-conjugate modulo
$\rad(w)$ (modulo $4\rad(w)$ when $E$ is cyclic), then $G$ contains no Hadamard
difference set. The proof adapts the alternating character products used for the
cyclic case.
\end{abstract}
\maketitle

\section{Introduction}

A \emph{Hadamard} (or \emph{Menon}) difference set is a $(v,k,\lambda)$ difference
set with parameters
\[
 (v,k,\lambda)=(4u^2,\;2u^2-u,\;u^2-u),
\]
of order $n=k-\lambda=u^2$. Throughout, $u$ is an odd integer with $u>1$. Then every
group containing such a difference set has order $4u^2$, and its Sylow $2$-subgroups
have order $4$; for abelian groups the Sylow $2$-subgroup is $C_4$ or
$C_2\times C_2$. For background we refer to the surveys
\cite{DavisJedwab,SchmidtUpdate} and to \cite{FLSS}.

Lander's conjecture \cite{Lander} asserts that if an abelian group $G$ contains a
$(v,k,\lambda)$ difference set and a prime $p$ divides $\gcd(v,n)$, then the Sylow
$p$-subgroup of $G$ is not cyclic. For Hadamard parameters with $u$ odd,
$\gcd(v,n)=u^2$. The conjecture is known when $n$ is a power of a
prime $p>3$ \cite{LMS} and, for Hadamard difference sets, for all orders $n\le 529$,
i.e.\ $u\le 23$, by Feng, Leung, Schmidt and Smith \cite{FLSS}, who also obtain
strong restrictions for $u=2^a3^b$ (here $u$ is even) with a cyclic Sylow $3$-subgroup. For individual
values of $u$, classical criteria (the exponent bound under self-conjugacy and the
field descent bounds of Leung and Schmidt \cite{LSfield}) exclude many abelian
groups; see Section~\ref{rem:classical}. For groups of order $4p^{2f}$, $p\ge5$ prime,
with a quotient $C_{p^f}\times C_2\times C_2$, nonexistence was proved by AbuGhneim
and Smith \cite{AbuGhneimSmith}, extending results of Iiams and Wan; very recently Schmidt \cite{Schmidt4p2} showed that no group of
order $4p^2$ with $p\equiv3\pmod 4$, $p\ge7$, contains a Hadamard difference set.

The cyclic case of Lander's conjecture for Hadamard parameters is the circulant
Hadamard conjecture of Ryser and Turyn \cite{Turyn}. A proof of it was announced in
September 2026 \cite{OAI}. The purpose of this note is to show that the method of
\cite{OAI} applies, with a simpler final step, to the other abelian $2$-part
$C_2\times C_2$, and more generally to every group of order $4u^2$ admitting a
suitable abelian quotient. We do not know of a previous result excluding
$C_2\times C_{2u^2}$ for all odd $u>1$.

\begin{definition}
Let $m\ge1$ and let $q$ be a prime with $q\nmid m$. We say that $q$ is
\emph{self-conjugate modulo $m$} if $q^j\equiv-1\pmod m$ for some
integer $j\ge0$. Equivalently, complex conjugation fixes every prime ideal above $q$
in $\Z[\zeta_m]$.
\end{definition}

\begin{theorem}\label{thm:main}
Let $u>1$ be odd and let $G$ be a group of order $4u^2$. Suppose that $G$ has a
normal subgroup $N$ with
\[
 G/N\;\cong\;E\times C_{w^2},\qquad |E|=4,\quad w>1,\quad w\mid u,\quad
 \gcd(w,u/w)=1,
\]
and put $r=\rad(w)$. Assume that every prime divisor of $u/w$ is self-conjugate
modulo $r$ if $E\cong C_2\times C_2$, and modulo $4r$ if $E\cong C_4$. Then $G$
contains no Hadamard difference set.
\end{theorem}

When $u/w=1$ the self-conjugacy hypothesis is empty and $N=1$. The case
$G=C_4\times C_{u^2}$ is the circulant Hadamard conjecture \cite{OAI}. When $u/w>1$
the group $N$, of order $(u/w)^2$, may be non-abelian, and $G$ need not be abelian.

\begin{corollary}\label{cor:klein}
For every odd $u>1$, the abelian group $C_2\times C_{2u^2}\cong C_2\times C_2\times
C_{u^2}$ contains no Hadamard difference set.
\end{corollary}

\begin{proof}
Take $N=1$ and $w=u$ in Theorem~\ref{thm:main}.
\end{proof}

\begin{corollary}\label{cor:lander}
Let $G$ be an abelian group of order $4u^2$, $u>1$ odd, and let $I_c$ be the set of
primes $p\mid u$ whose Sylow $p$-subgroup is cyclic. Suppose that there is a nonempty
set $T\subseteq I_c$ such that every prime $q\mid u$ with $q\notin T$ is
self-conjugate modulo $r_T=\prod_{p\in T}p$ (modulo $4r_T$ if the Sylow $2$-subgroup
is cyclic). Then $G$ contains no Hadamard difference set; in particular, Lander's
conjecture holds for Hadamard difference sets in $G$. This applies with $T=I_c$
whenever all odd Sylow subgroups of $G$ are cyclic, i.e.\ $G\cong C_{4u^2}$ or
$G\cong C_2\times C_{2u^2}$.
\end{corollary}

\begin{proof}
Write $G=E\times P_T\times Q$, where $E$ is the Sylow $2$-subgroup, $P_T$ is the
product of the Sylow $p$-subgroups with $p\in T$ and $Q$ is the product of the other
odd Sylow subgroups. Then $P_T\cong C_{w^2}$ with $w=\prod_{p\in T}p^{v_p(u)}>1$,
$\gcd(w,u/w)=1$, $\rad(w)=r_T$, and the primes dividing $u/w$ are the primes
$q\mid u$ with $q\notin T$. Theorem~\ref{thm:main} applies with $N=Q$.
\end{proof}

\begin{remark}
The self-conjugacy condition of Corollary~\ref{cor:lander} concerns the primes
outside $T$ (among them all primes with non-cyclic Sylow subgroups), and only modulo
the radical $r_T$. It is of a different nature from the classical self-conjugacy hypotheses
(Turyn's exponent bound and its refinements \cite{Turyn,DavisJedwab,SchmidtUpdate}),
which require a prime $p$ dividing $u$ to be self-conjugate modulo the $p$-free
part of the exponent of $G$.
\end{remark}

The proof follows \cite{OAI} closely. Section~\ref{sec:local} recalls the local
comparison of two character values; Section~\ref{sec:alt} proves that alternating
products of character values are roots of unity of odd order, under the
self-conjugacy hypothesis at the primes of $u/w$; Section~\ref{sec:proof} contains
the binary step for both possible $2$-parts. Section~\ref{sec:remarks} explains
why the hypotheses cannot simply be dropped from the argument and describes the
ancillary computations.

\section{Group rings and local lemmas}\label{sec:local}

For a finite group $H$ and a commutative ring $R\subseteq\C$ closed under complex
conjugation, $R[H]$ carries the involution
$x=\sum x_h h\mapsto x^*=\sum\overline{x_h}\,h^{-1}$. A subset $D$ of a group $G$
of order $4u^2$ which is a Hadamard difference set gives
\[
 h:=G-2D\in\Z[G]\qquad\text{with}\qquad hh^*=4u^2 .
\]
(Conversely, such an $h$ with coefficients $\pm1$ comes from a Hadamard difference
set or from the complement of one.) Indeed $DD^*=n+\lambda G$ with $n=u^2$, and $(G-2D)(G-2D)^*=(4u^2-4k+4\lambda)G+4n
=4u^2$. Every coefficient of $h$ is $\pm1$.

For an abelian group $P$ and a character $\chi$ of $P$ we write
$\chi(x)=\sum_z x_z\chi(z)$; evaluation is a ring homomorphism and
$\chi(x^*)=\overline{\chi(x)}$.

\begin{lemma}\label{lem:local}
Let $p$ be a prime, $L\ge1$ with $p\nmid L$, and let $A$ be the localization of
$\Z[\zeta_L]$ at a prime ideal above $p$. Then $A$ is a discrete valuation ring
with uniformizer $p$. For $k\ge1$ let $\xi$ be a primitive $p^k$-th root of unity
and $D=(p-1)p^{k-1}$. Then $A[\xi]$ is a discrete valuation ring with uniformizer
$\xi-1$, it is free over $A$ with basis $1,\xi,\dots,\xi^{D-1}$, and $p$ is a unit
times $(\xi-1)^D$. Consequently, if $v$ denotes the valuation of $A[\xi]$
normalized by $v(p)=1$, then for $z\in A[\xi]$ and $\ell\ge0$ we have
$v(z)\ge\ell\iff z\in p^\ell A[\xi]$, and for $R=\sum_{j<D}r_jX^j\in A[X]$,
\[
 R(\xi)\in p^\ell A[\xi]\iff r_j\in p^\ell A\ \text{ for all } j .
\]
\end{lemma}

\begin{proof}
These are standard facts: $p$ is unramified in $\Q(\zeta_L)$ and totally ramified
in $\Q(\zeta_L,\xi)/\Q(\zeta_L)$, with $\Phi_{p^k}(1+Y)$ Eisenstein over $A$; see
e.g.\ \cite[Ch.~2]{Washington}, or the self-contained proof in
\cite[Lemma~2.1]{OAI}. The valuation statement holds because
$p^\ell A[\xi]=(\xi-1)^{\ell D}A[\xi]$ is the set of elements of valuation at least
$\ell$, and the last statement follows from $p^\ell A[\xi]=\bigoplus_j p^\ell
A\,\xi^j$.
\end{proof}

\begin{lemma}[Character comparison {\cite[Lemma~3.1]{OAI}}]\label{lem:comparison}
Let $A$ be as in Lemma~\ref{lem:local}, $e\ge1$, and let $F,K\in A[C_{p^e}]$
satisfy $FK=p^e b$ with $b\in A^\times$. Let $\rho$ be a primitive $p$-th root of
unity. Then $F(\rho)/F(1)$ and $K(\rho)/K(1)$ are units of $A[\rho]$ congruent to
$1$ modulo $\rho-1$.
\end{lemma}

\begin{proof}
Here $F(1)$, $F(\rho)$ denote the images of $F$ under the ring homomorphisms
determined by $X\mapsto 1$ and $X\mapsto\rho$, $X$ the chosen generator. Since $F(1)K(1)=F(\rho)K(\rho)=p^eb\neq0$, all four
values are nonzero, and the two ratios are inverse to each other; it suffices to
prove the claim for one of them. We argue by induction on $e$.

If $e=1$, the valuations of $F(1)$ and $K(1)$ in $A$ sum to $1$, so one of them,
say $F(1)$, is a unit. As $F(\rho)\equiv F(1)\pmod{\rho-1}$, the ratio
$F(\rho)/F(1)$ is a unit congruent to $1$.

Let $e\ge2$ and let $\xi$ be a primitive $p^e$-th root of unity. In the discrete
valuation ring $A[\xi]$, normalized by $v(p)=1$, we have $v(F(\xi))+v(K(\xi))=e\ge2$,
so after exchanging $F$ and $K$ we may assume $v(F(\xi))\ge1$, i.e.\
$F(\xi)\in pA[\xi]$. Write $F=Q\Phi_{p^e}+R$ in $A[X]$ with $\deg R<D$. Since
$R(\xi)=F(\xi)$, Lemma~\ref{lem:local} gives $R\in pA[X]$. Let
$\pi:A[C_{p^e}]\to A[C_{p^{e-1}}]$ be the projection sending $X$ to a generator.
Since $\pi(\Phi_{p^e})=\sum_{j<p}X^{jp^{e-1}}\mapsto p$, we get
$\pi(F)\in pA[C_{p^{e-1}}]$. Put $F'=\pi(F)/p$ and $K'=\pi(K)$. Then
$F'K'=p^{e-1}b$ (cancellation of $p$ is legitimate since $A[C_{p^{e-1}}]$ is a free
$A$-module), and since evaluation at $1$ and at $\rho$ factors through $\pi$ (as
$\rho^{p^{e-1}}=1$), the two ratios are unchanged. The induction hypothesis
applies to $(F',K')$.
\end{proof}

\begin{remark}\label{rem:exact}
The hypothesis that the $p$-adic valuation of the scalar equals the exponent $e$
of the group order is essential: for an odd prime $p$, $J=\sum_{z\in C_p}z$ and $F=p-2J$ one has
$FF^*=p^2$ in $\Z[C_p]$, but $F(\rho)/F(1)=-1$ \cite[Remark~3.2]{OAI}.
\end{remark}

\begin{lemma}[{\cite[Lemma~3.3]{OAI}}]\label{lem:roots}
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Kronecker)} An algebraic integer all of whose complex conjugates
have absolute value $1$ is a root of unity.
\item Let $\p$ be a prime ideal of $\Z[\zeta_M]$ above the prime $\ell$. A root of
unity $\zeta\in\Z[\zeta_M]$ with $\zeta\equiv1\pmod\p$ has $\ell$-power order.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) is classical. For (ii), if the order of $\zeta$ is $\ell^a m$ with $\ell\nmid m$,
then $\eta=\zeta^{\ell^a}$ has order $m$ and $\eta\equiv1\pmod\p$; if $m>1$, then
$0=1+\eta+\dots+\eta^{m-1}\equiv m\pmod \p$, contradicting $\ell\nmid m$.
\end{proof}

\section{Alternating character products}\label{sec:alt}

Fix odd integers $u>1$ and $w>1$ with $w\mid u$ and $\gcd(w,u/w)=1$. Let $I$ be the
set of primes dividing $w$, $r=\prod_{p\in I}p$, and let $P=C_{w^2}$, written as the
product of its cyclic Sylow subgroups $P_p\cong C_{p^{e_p}}$ with
$e_p=2v_p(w)=v_p(u^2)$. Fix $m_0\in\{1,4\}$ and put
\[
 B=\Z[\zeta_{m_0r}],\qquad K_0=\Q(\zeta_{m_0r}).
\]
For each $p\in I$ fix a generator $X_p$ of $P_p$ and a primitive $p$-th root of
unity $\rho_p\in B$. For $S\subseteq I$ let $\chi_S$ be the character of $P$ with
$\chi_S(X_p)=\rho_p$ for $p\in S$ and $\chi_S(X_p)=1$ for $p\notin S$. For
$x\in\Z[\zeta_{m_0}][P]$ put $x_S=\chi_S(x)\in B$ and $\eps_S=(-1)^{|S|}$.

\begin{proposition}[{cf.\ \cite[Proposition~3.4]{OAI}}]\label{prop:alt}
Assume that every prime divisor of $u/w$ is self-conjugate modulo $m_0r$. Let
$x\in\Z[\zeta_{m_0}][P]$ satisfy $xx^*=u^2$. Then
\[
 \Delta(x)=\prod_{S\subseteq I}x_S^{\eps_S}
\]
is a root of unity in $B$ whose order is a power of $p$ for every $p\in I$. In
particular its order is odd.
\end{proposition}

\begin{proof}
Applying $\chi_S$ to $xx^*=u^2$ gives $x_S\overline{x_S}=u^2$; in particular
$x_S\ne0$ and $\Delta(x)\in K_0^\times$. Since $B$ is a Dedekind domain, it suffices
to show $v_\p(\Delta(x))\ge0$ for every nonzero prime $\p$ of $B$. Let $\ell$ be the
rational prime below $\p$.

\smallskip\noindent\emph{Case $\ell\nmid u$.} Then $u^2$ is a unit at $\p$, hence
so is every $x_S$, and $v_\p(\Delta(x))=0$.

\smallskip\noindent\emph{Case $\ell=q\mid u/w$.} Then $q\nmid m_0r$, so $q$ is
unramified in $K_0$, and complex conjugation fixes $\p$ by the self-conjugacy
hypothesis. Hence $v_\p(\overline{x_S})=v_{\overline\p}(x_S)=v_\p(x_S)$, and
$x_S\overline{x_S}=u^2$ gives $v_\p(x_S)=v_q(u)$ for every $S$. Since
$\sum_{S\subseteq I}\eps_S=(1-1)^{|I|}=0$, we get $v_\p(\Delta(x))=0$.

\smallskip\noindent\emph{Case $\ell=p\in I$.} Put $L=m_0r/p$, so $p\nmid L$ and
$A_0:=\Z[\zeta_L]\subseteq B$ contains $\zeta_{m_0}$ and all $\rho_q$, $q\in
I\setminus\{p\}$. Let $A$ be the localization of $A_0$ at $\p\cap A_0$. Fix
$S\subseteq I\setminus\{p\}$. Evaluating every component $P_q$, $q\ne p$, by
$\chi_S$ and keeping $X_p$ as a variable defines a ring homomorphism
$\Z[\zeta_{m_0}][P]\to A_0[P_p]$ compatible with the involutions; let $F,K$ be the
images of $x,x^*$. Then
\[
 FK=u^2=p^{e_p}b,\qquad b=u^2/p^{e_p}\in\Z,\quad p\nmid b,
\]
so $b\in A^\times$, and $P_p\cong C_{p^{e_p}}$ with $e_p\ge 2$. By
Lemma~\ref{lem:comparison},
\[
 \frac{x_{S\cup\{p\}}}{x_S}=\frac{F(\rho_p)}{F(1)}\in A[\rho_p]^\times,\qquad
 \frac{x_{S\cup\{p\}}}{x_S}\equiv 1\pmod{\rho_p-1}.
\]
Since $A[\rho_p]\subseteq B_\p$ and $\rho_p-1\in\p$, each such ratio is a unit of
$B_\p$ congruent to $1$ modulo $\p$. Pairing $S$ with $S\cup\{p\}$,
\[
 \Delta(x)=\prod_{S\subseteq I\setminus\{p\}}
 \Bigl(\frac{x_S}{x_{S\cup\{p\}}}\Bigr)^{\eps_S},
\]
so $\Delta(x)\in B_\p^\times$ and $\Delta(x)\equiv1\pmod\p$.

\smallskip
Thus $\Delta(x)\in B$. For every embedding $\sigma:K_0\to\C$ we have
$\sigma(\overline{y})=\overline{\sigma(y)}$ ($K_0$ is abelian), hence
$|\sigma(x_S)|=u$ for all $S$, and $|\sigma(\Delta(x))|=u^{\sum\eps_S}=1$. By
Lemma~\ref{lem:roots}(i), $\Delta(x)$ is a root of unity. For $p\in I$ choose a
prime $\p\mid p$; by the last case $\Delta(x)\equiv1\pmod\p$, so its order is a
power of $p$ by Lemma~\ref{lem:roots}(ii).
\end{proof}

\begin{remark}
If $|I|\ge2$ the proposition gives $\Delta(x)=1$. For $u=w=p^a$ the order can be
$p$: $x=p^aX_p$ gives $\Delta(x)=\rho_p^{-1}$ \cite[Section~3]{OAI}.
\end{remark}

\section{\texorpdfstring{Proof of Theorem~\ref{thm:main}}{Proof of the main theorem}}\label{sec:proof}

Let $D\subseteq G$ be a Hadamard difference set, $h=G-2D$, and let
$\bar h\in\Z[G/N]$ be the image of $h$. Then $\bar h\bar h^*=4u^2$, and every
coefficient of $\bar h$ is a sum of $|N|=(u/w)^2$ signs, hence an odd integer.
Identify $G/N=E\times P$ with $P=C_{w^2}$, and let $I,r,\chi_S,\eps_S$ be as in
Section~\ref{sec:alt}. Put
\[
 J=\sum_{z\in P}z\in\Z[P].
\]
For $S\ne\varnothing$, $\chi_S$ is a nontrivial character, so $J_S=0$; and
$J_\varnothing=w^2$.

We shall use the following elementary device \cite[Lemma~4.1]{OAI}. Let $O$ be a
discrete valuation ring with maximal ideal $\n$ and residue field
$k=O/\n$, and let $0\ne t\in\n$. Then $1+tO$ is a subgroup of $O^\times$ and
\begin{equation}\label{eq:lambda}
 \lambda_t:1+tO\to(k,+),\qquad \lambda_t(1+tL)=L\bmod\n
\end{equation}
is a homomorphism, because $\bigl((1+tL)(1+tM)-1\bigr)/t=L+M+tLM$ and
$\bigl((1+tL)^{-1}-1\bigr)/t=-L/(1+tL)$.

\subsection{\texorpdfstring{The case $E\cong C_2\times C_2$}{The Klein case}}
Write $E=\{1,y_1,y_2,y_1y_2\}$ and
\[
 \bar h=H_0+y_1H_1+y_2H_2+y_1y_2H_3,\qquad H_j\in\Z[P],
\]
where all coefficients of all $H_j$ are odd. For the four characters $\psi$ of $E$,
put $x^{\psi}=\tfrac12\psi(\bar h)\in\Z[P]$:
\[
 c=\tfrac{H_0+H_1+H_2+H_3}{2},\quad
 d_1=\tfrac{H_0-H_1+H_2-H_3}{2},\quad
 d_2=\tfrac{H_0+H_1-H_2-H_3}{2},\quad
 d_3=\tfrac{H_0-H_1-H_2+H_3}{2}.
\]
Each coefficient is half a sum of four odd integers, hence an integer. Since $\psi$
is real-valued, evaluation at $\psi$ commutes with ${}^*$, so
$cc^*=d_id_i^*=u^2$. We have the exact identities
\begin{equation}\label{eq:klein-diff}
 d_i-c=-2b_i,\qquad b_1=\tfrac{H_1+H_3}{2},\ b_2=\tfrac{H_2+H_3}{2},\
 b_3=\tfrac{H_1+H_2}{2}\in\Z[P],
\end{equation}
and
\begin{equation}\label{eq:klein-sum}
 b_1+b_2+b_3=H_1+H_2+H_3=J+2V,\qquad V\in\Z[P],
\end{equation}
because each coefficient of $H_1+H_2+H_3$ is a sum of three odd integers.

Apply Proposition~\ref{prop:alt} with $m_0=1$ (the hypothesis is that every prime
divisor of $u/w$ is self-conjugate modulo $r$): $\Delta(c)$ and $\Delta(d_i)$ are
roots of unity of odd order, hence so is $R_i=\Delta(d_i)/\Delta(c)$.

Let $\m$ be a prime of $B=\Z[\zeta_r]$ above $2$, $O=B_\m$, $\n=\m O$, $k=O/\n$. As
$r$ is odd, $2$ is unramified in $B$ and $\n=2O$. Each $c_S$ is a unit of $O$
since $c_S\overline{c_S}=u^2$ is odd. By \eqref{eq:klein-diff},
\[
 r_{i,S}:=\frac{(d_i)_S}{c_S}=1+2L_{i,S},\qquad L_{i,S}=-\frac{(b_i)_S}{c_S}\in O,
\]
so $r_{i,S}\in1+2O$ and $R_i=\prod_S r_{i,S}^{\eps_S}\in 1+2O$. A root of unity of
odd order congruent to $1$ modulo $\m$ equals $1$ by Lemma~\ref{lem:roots}(ii)
(with $\ell=2$). Hence $R_i=1$, and applying $\lambda_2$,
\[
 \sum_{S\subseteq I}\eps_S\frac{(b_i)_S}{c_S}\equiv0\pmod\n\qquad(i=1,2,3).
\]
Summing over $i$ and using \eqref{eq:klein-sum},
\[
 0\equiv\sum_{S\subseteq I}\eps_S\frac{J_S+2V_S}{c_S}
 \equiv\sum_{S\subseteq I}\eps_S\frac{J_S}{c_S}=\frac{w^2}{c_\varnothing}
 \pmod\n.
\]
But $w^2/c_\varnothing$ is a unit of $O$. This contradiction proves the theorem when
$E\cong C_2\times C_2$.

\subsection{\texorpdfstring{The case $E\cong C_4$}{The cyclic case}}
This is the argument of \cite[Section~4]{OAI}, which we include for completeness, now with
$P=C_{w^2}$ and the scalar $u^2$. Let $Z$ generate $E$ and write
$\bar h=H_0+ZH_1+Z^2H_2+Z^3H_3$ with all coefficients of the $H_j\in\Z[P]$ odd. Put
\[
 c=\tfrac{H_0+H_1+H_2+H_3}{2},\quad d=\tfrac{H_0-H_1+H_2-H_3}{2},\quad
 g=\tfrac{H_0-H_2}{2}+i\,\tfrac{H_1-H_3}{2},
\]
the halves of the evaluations of $\bar h$ at $Z=1,-1,i$. They lie in $\Z[P]$,
$\Z[P]$, $\Z[i][P]$ and satisfy $cc^*=dd^*=gg^*=u^2$. With $b=(H_1+H_3)/2$ one has
\[
 d-c=-2b,\qquad g-c=(i-1)b-(H_2+iH_3),\qquad H_2+iH_3=(1+i)J+2U,
\]
with $U\in\Z[i][P]$ (each coefficient $\alpha+i\beta$ of $H_2+iH_3$ has $\alpha,\beta$
odd). Apply Proposition~\ref{prop:alt} with $m_0=4$ (the hypothesis is that every
prime divisor of $u/w$ is self-conjugate modulo $4r$; note $\Z[P]\subseteq\Z[i][P]$).
Then $R=\Delta(d)/\Delta(c)$ and $W=\Delta(g)/\Delta(c)$ are roots of unity of odd
order in $B=\Z[\zeta_{4r}]$.

Let $\m$ be a prime of $B$ above $2$, $O=B_\m$, $\n=\m O$. Here $1+i$ is a
uniformizer of $O$, the image of $i$ in $k$ is $1$, and every $c_S$ is a unit. Using
$i-1=i(1+i)$ and $2=(1+i)(1-i)$,
\[
 \frac{d_S}{c_S}=1+2L_{r,S},\quad L_{r,S}=-\frac{b_S}{c_S};\qquad
 \frac{g_S}{c_S}=1+(1+i)L_{w,S},\quad
 L_{w,S}=i\frac{b_S}{c_S}-\frac{J_S}{c_S}-(1-i)\frac{U_S}{c_S}.
\]
Hence $R,W\equiv1\pmod\m$, so $R=W=1$ by Lemma~\ref{lem:roots}(ii). Applying
$\lambda_2$ and $\lambda_{1+i}$,
\[
 \sum_S\eps_S L_{r,S}\equiv0,\qquad \sum_S\eps_S L_{w,S}\equiv0\pmod\n .
\]
Since $L_{r,S}+L_{w,S}=(i-1)\frac{b_S}{c_S}-\frac{J_S}{c_S}-(1-i)\frac{U_S}{c_S}
\equiv-\frac{J_S}{c_S}=\frac{J_S}{c_S}\pmod\n$ (the residue field has characteristic $2$), adding gives
$w^2/c_\varnothing\equiv0\pmod\n$, a contradiction. This completes the proof of
Theorem~\ref{thm:main}. \qed

\section{Remarks on the hypotheses and computations}\label{sec:remarks}

\subsection{The exponent condition}
The argument needs the $p$-part of the cyclic quotient to have order exactly
$p^{v_p(u^2)}$ (Remark~\ref{rem:exact}). This is not a technicality: Hadamard
difference sets exist in $C_2\times C_2\times C_3\times C_3$ and in
$C_4\times C_3\times C_3$ (explicit $(36,15,6)$ difference sets are verified in the
ancillary script). Projecting the first one onto
$C_2\times C_2\times C_3$, whose $3$-part has order $3<9=u^2$, one finds
$\Delta(c)=-1$, $\Delta(d_1)=1$, $\Delta(d_2)=\Delta(d_3)=-1$, so
$R_1=-1\neq1$: some alternating products have even order, and the argument
correctly breaks down.

\subsection{The self-conjugacy condition}
At a prime $\p$ above $q\mid u/w$ the comparison lemma is not available, and
without self-conjugacy the values $x_S$ may lie above different primes over $q$.
The following example (which is not itself in the setting of
Proposition~\ref{prop:alt}, where the scalar is $u^2$ and $P=C_{w^2}$) illustrates
this local phenomenon: in $\Z[i][C_3]$ the element $x=-i+(1+i)X+(1+i)X^2$ satisfies
$xx^*=5$, while $x(1)=2+i$ and $x(\rho)=-1-2i$ generate the two distinct primes
above $5$ in $\Z[i]$; the quotient $x(1)/x(\rho)$ is not integral. Here $5$ is not
self-conjugate modulo $12$ (it is modulo $3$).

\subsection{Comparison with classical criteria}\label{rem:classical}
For an individual $u$, many of the groups covered by Corollary~\ref{cor:lander} were
already excluded by classical results. We mention two criteria for
$G=C_2\times C_{2u^2}$, $u$ odd. When $u$ is a prime power the first one alone
excludes $G$, since the $p$-free part of $\exp G$ is $2$ and every odd prime is
self-conjugate modulo $2$; we therefore assume that $u$ is not a prime power.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The exponent bound under self-conjugacy (Turyn \cite{Turyn}; Arasu, Davis and
Jedwab \cite{ADJ}; see \cite[Thm.~2.5]{SchmidtUpdate}): if a prime $p\mid u$ with
$p^a\Vert u$ is self-conjugate modulo the $p$-free part $2(u/p^a)^2$ of $\exp G$, the
cyclic Sylow $p$-subgroup, of exponent $p^{2a}>p^a$, is impossible.
\item The field descent bound of Leung and Schmidt \cite[Thm.~4.3]{LSfield} with
$A=C_{u^2}$ and $H=C_2\times C_2$ (so that $\gcd(|A|,|H|)=\gcd(n,|H|)=1$):
$n=u^2\le |H|F^2/(4\varphi(F))=F^2/\varphi(F)$, where
$F=\gcd\bigl(u^2,F(2u^2,u^2)\bigr)$.
\end{enumerate}
By our computation (ancillary script, Part~F), these two criteria exclude
$C_2\times C_{2u^2}$ for every odd $u<11715$ that is not a prime power, and among
$u\le 2\cdot10^5$ exactly $u\in\{11715,\,16401,\,82005\}$ survive. For the cyclic
group $C_{4u^2}$ we combined the exponent bound (with $p$-free part $4(u/p^a)^2$)
with the bound $u\varphi(u)\le F(u^2,u)$ of \cite[Cor.~4.5]{LSfield}; the same three
values survive, in agreement with \cite[Cor.~4.5]{LSfield}, which excludes circulant
Hadamard matrices of order $4<v<548\,964\,900=4\cdot11715^2$. We have not applied other known
criteria, so the novelty of Corollary~\ref{cor:klein} lies in its uniformity in $u$
rather than in any particular small case.

\subsection{Ancillary computations}
The script \texttt{anc/verify\_hds.py} (exact integer arithmetic, except for a
floating-point pre-filter whose survivors are all checked exactly; about one minute
in total; it requires \texttt{numpy})
\begin{itemize}
\item checks the identities \eqref{eq:klein-diff}, \eqref{eq:klein-sum} and those
of the cyclic case on random sign arrays;
\item enumerates all $x\in\Z[C_9]$ and all $x\in\Z[i][C_9]$ with $xx^*=9$ (there are
$108$ and $432$ of them) and verifies Proposition~\ref{prop:alt} for each of them:
$\Delta(x)$ is integral, is a root of unity of order $1$ or $3$, and is congruent to
$1$ above $3$;
\item verifies the two $(36,15,6)$ difference sets and the computations of
Section~\ref{sec:remarks};
\item counts the abelian groups of order $4u^2$, $u$ odd, $u\le 105$, covered by
Corollary~\ref{cor:lander}: of $424$ groups, $204$ have no cyclic odd Sylow
subgroup, $104$ have all odd Sylow subgroups cyclic, $53$ others are covered through
the self-conjugacy hypothesis (for some choice of $T$), and $63$ satisfy the
hypothesis of Lander's conjecture but are not covered;
\item carries out the comparison of Section~\ref{rem:classical}.
\end{itemize}


\begin{thebibliography}{99}

\bibitem{DavisJedwab}
J.~A.~Davis and J.~Jedwab, \emph{A survey of Hadamard difference sets}, in: Groups,
Difference Sets, and the Monster (K.~T.~Arasu, J.~F.~Dillon, K.~Harada, S.~Sehgal,
R.~Solomon, eds.), de Gruyter, 1996, 145--156.

\bibitem{AbuGhneimSmith}
O.~A.~AbuGhneim and K.~W.~Smith, \emph{Tightening Turyn's bound for Hadamard
difference sets}, J.~Algebraic Combin.\ \textbf{27} (2008), 187--203.

\bibitem{ADJ}
K.~T.~Arasu, J.~A.~Davis and J.~Jedwab, \emph{A nonexistence result for abelian
Menon difference sets using perfect binary arrays}, Combinatorica \textbf{15}
(1995), 311--317.

\bibitem{FLSS}
T.~Feng, K.~H.~Leung, B.~Schmidt and K.~W.~Smith, \emph{Hadamard difference sets
related to Lander's conjecture}, J.~Algebra \textbf{403} (2014), 29--47.

\bibitem{Lander}
E.~S.~Lander, \emph{Symmetric Designs: an Algebraic Approach}, London Math.\ Soc.\
Lecture Note Ser.\ \textbf{74}, Cambridge University Press, 1983.

\bibitem{LMS}
K.~H.~Leung, S.~L.~Ma and B.~Schmidt, \emph{Nonexistence of abelian difference
sets: Lander's conjecture for prime power orders}, Trans.\ Amer.\ Math.\ Soc.\
\textbf{356} (2004), 4343--4358.

\bibitem{LSfield}
K.~H.~Leung and B.~Schmidt, \emph{The field descent method}, Des.\ Codes Cryptogr.\
\textbf{36} (2005), 171--188.

\bibitem{OAI}
OpenAI, \emph{The circulant Hadamard conjecture}, preprint, September 23, 2026,
\url{https://github.com/openai/math}.

\bibitem{Schmidt4p2}
B.~Schmidt, \emph{Nonexistence of Hadamard difference sets in groups of order $4p^2$
with $p\equiv3\pmod4$, $p\ge7$}, preprint, October 2026, arXiv:2610.37417.

\bibitem{SchmidtUpdate}
D.~Jungnickel and B.~Schmidt, \emph{Difference sets: an update}, in: Geometry,
Combinatorial Designs and Related Structures (Proc.\ First Pythagorean Conf.),
London Math.\ Soc.\ Lecture Note Ser.\ \textbf{245}, Cambridge University Press,
1997, 89--112.

\bibitem{Turyn}
R.~J.~Turyn, \emph{Character sums and difference sets}, Pacific J.\ Math.\
\textbf{15} (1965), 319--346.

\bibitem{Washington}
L.~C.~Washington, \emph{Introduction to Cyclotomic Fields}, 2nd ed., Grad.\ Texts
in Math.\ \textbf{83}, Springer, 1997.

\end{thebibliography}
\end{document}